\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hmargin=1.12in,vmargin=0.98in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Worst-start mixing and early mutual information in finite-range asymmetric exclusion},
  pdfauthor={Mark Gladden - Astra 6.3}
}

\title{Worst-start mixing and early mutual information in finite-range asymmetric exclusion}
\author{Mark Gladden - Astra 6.3\\ EQP.ai research laboratory}
\date{}

\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\cE}{\mathcal E}
\newcommand{\calR}{\mathcal R}
\newcommand{\calH}{\mathcal H}
\allowdisplaybreaks[2]

\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{slashbig}{002F}
\fi
\begin{document}
\maketitle
\begin{abstract}
We consider exclusion on the even ring at half filling with fixed
translation-invariant finite-range jump rates. The displacements generate
the integers, the drift is nonzero, and an attempted jump from an occupied
site tests only its destination for vacancy. In per-site time, the
worst-start mixing time at any fixed total variation tolerance is bounded
below by a constant times \(n^{3/2}\) and above by \(n^{3/2}\) times a
polylogarithmic factor. For two full stationary rows at lag \(t\), the
mutual information is at least a constant times \(nt^{-2/3}\) for
\(1\le t\le c n^{3/2}\) with a rate-dependent \(c>0\). The upper bound is
\(nt^{-2/3}\) times a polylogarithmic factor for \(1\le t\le n^{3/2}\).
We compare the endpoints with drift-matched TASEP at a cost bounded by
the dissipated entropy. In the reference process we bound a fractional
likelihood moment for mixing and a weighted count of attainable outputs
for mutual information.
\end{abstract}

\section{Model and results}

Let \(n\) be even and let \(\Omega_n\) be the set of binary rows on
\(\mathbb Z/n\mathbb Z\) with \(n/2\) ones. Write \(\pi\) for the uniform law
on \(\Omega_n\). For each site \(i\) and displacement \(k\ne0\), an
independent clock of rate \(p_k\) attempts to move a particle from \(i\)
to \(i+k\). The attempt succeeds exactly when the source is occupied and
the destination is vacant. The rates are fixed, nonnegative, and finitely
supported. Assume
\[
 \gcd\{|k|:p_k>0\}=1,\qquad b=\sum_k kp_k\ne0.
\]
By reflection we may take \(b>0\).
Write \(P_t\) for the occupation semigroup and \(Q_t\) for the totally
asymmetric simple exclusion process (TASEP) with only right unit jumps
at rate \(b\). All times for \(P\) and \(Q\) are in these per-site units.
We use rate-one units explicitly when studying the reference diagrams.

For probability laws on \(\Omega_n\) use the total variation distance
\[
 \|\mu-\nu\|_{\TV}=\tfrac12\sum_{y\in\Omega_n}|\mu(y)-\nu(y)|.
\]
Write \(d(t)=\max_{x\in\Omega_n}\|P_t(x,\cdot)-\pi\|_{\TV}\) and
\(t_{\rm mix}(\varepsilon)=\inf\{t\ge0:d(t)\le\varepsilon\}\).
The mutual information of two stationary rows at lag \(t\) is
\[
 I(t)=D\big(\pi(dx)P_t(x,dy)\,\Vert\,\pi\otimes\pi\big),
\]
where \(D\) is relative entropy with natural logarithms.

\begin{theorem}\label{thm:main}
For every fixed \(0<\varepsilon<1\), there are positive constants
\(c_{p,\varepsilon},C_{p,\varepsilon},C_p\) such that, for all sufficiently
large even \(n\),
\[
 c_{p,\varepsilon} n^{3/2}\le t_{\rm mix}(\varepsilon)
      \le C_{p,\varepsilon} n^{3/2}(1+\log n)^{C_p}.
\]
There are positive constants \(c_p,c'_p,C_p\) such that
\[
 \begin{aligned}
 I(t)&\ge c'_p n t^{-2/3} &&(1\le t\le c_p n^{3/2}),\\
 I(t)&\le C_p(1+\log n)^{C_p} n t^{-2/3} &&(1\le t\le n^{3/2}).
 \end{aligned}
\]
The constants may depend on the fixed jump rates.
\end{theorem}

For example, take \(p_2=p_3=1\) and all other rates zero. The support
generates \(\mathbb Z\) since \(3-2=1\). A particle can pass an occupied
site on a jump of length two or three. The reference rate is \(5\).
At time \(t=n\), a stationary pair retains between \(c n^{1/3}\) and
\(C(1+\log n)^C n^{1/3}\) nats about the first row.

Schmid and Sly~\cite[Theorem 1.1]{SchmidSly} give the sharper order
\(n^{3/2}\) for circle TASEP at half filling. We use their upper bound for an operator
contraction and the stationary current tail estimate of Landon and
Sosoe~\cite[Theorems 2.3--2.4]{LandonSosoe}. The other probabilistic
input is the two-class invariant queue law of Ferrari and
Martin~\cite[Section 2.1 and Theorem 2.1]{FerrariMartin}.
The circle argument uses finite-time current tails on the line.
Peng~\cite[Theorems 1.1--1.2]{Peng} studies convergence of rescaled
line heights, including weak convergence of conditional laws under
a uniform integrability hypothesis. We use Peng's local generator
comparison and work directly with the microscopic ring kernels.

The proof proceeds as follows. Section~\ref{sec:comparison} obtains an
entropy-paid endpoint comparison and two consequences of a bilinear
energy estimate. Section~\ref{sec:geometry} confines optimal paths
using the terminal row, bounds the number of candidate middle cuts in
expectation, and controls atypical terminal intervals uniformly over
inputs. Section~\ref{sec:redraw} uses these bounds to redraw a
comparison row and obtain the reference likelihood moment for mixing.
Section~\ref{sec:upper} encodes reference endpoints for the stationary
upper bound. Section~\ref{sec:lower} uses block counts for the two lower
bounds.

In estimates below \(L=\log n\), and \(C,c\) denote positive constants
that may change from line to line. A polylogarithmic bound means
\(C(1+L)^C\) with constants independent of \(n\) and time in the
specified range. We take \(n\) sufficiently large. A negligible
probability is \(O_A(n^{-A})\) for every fixed \(A>0\).

\section{Comparison at equal drift}\label{sec:comparison}

Write \(G,G_0\) for the generators of \(P,Q\), with adjoints in
\(L^2(\pi)\). Write \(A_{i,j}\) for the generator of one unit-rate
attempt on the ordered pair \((i,j)\). Its column at configuration \(x\)
sums to \(x_j-x_i\). The sum over translates of this difference is
zero, which proves uniform stationarity in every count sector.
For a jump from \(i\) to \(i+k\), subtract the sum of
directed adjacent attempt generators along the interval between the
endpoints in the direction of the jump. The column sums telescope.
The difference has zero rows and columns on each set of rows with
fixed exterior and fixed particle count in that interval. Summing
over translates, the subtracted unit attempts have coefficients
\(r_\pm=\sum_{\pm k>0}|k|p_k\) in the two directions. Since
\(r_+-r_-=b\), subtracting \(G_0\) leaves the local differences and
symmetric unit exchanges of coefficient \(r_-\). Each symmetric
exchange also has zero rows and columns on its local sets of rows.
We call these sets fibres. Thus \(G-G_0=\sum_i H_i\) with bounded
windows, bounded coefficients, and bounded multiplicity of windows
at any bond.

For a stationary generator \(J\), define
\[
 \cE_J(v)=-\langle v,Jv\rangle_\pi
     =\tfrac12\sum_{x\ne y}\pi(x)J(x,y)(v(y)-v(x))^2
\]
for real \(v\). Undirected adjacent swaps connect each fibre. A
finite simple path from \(0\) to \(1\) using steps in
\(\{\pm k:p_k>0\}\) exists by the gcd assumption. Its edge
transpositions in order followed by the reverse list with the last
edge omitted implement the transposition of \(0,1\). At large \(n\)
this word translates to every adjacent pair on the ring. Telescoping
and Cauchy--Schwarz bound its squared difference by the sum of those
of its letters times the word length. Every prefix is a permutation
preserving \(\pi\), and on an unoriented support edge the two
orientations contribute equal squared differences under \(\pi\) by
exchanging its endpoints. This comparison only needs a positive rate
in one orientation of each letter of the word. A given supported edge
occurs in at most the length of the word among all its translates.
The adjacent energy is therefore at most \(C\cE_G\). Conversely,
adjacent transpositions along an interval realize the physical exchanges, so
\(\cE_G\le C\cE_{G_0}\). The word construction implies undirected
connectivity of the physical state graph. On a finite graph positive
stationary mass precludes transitions between distinct communicating
classes, since any closed class has zero incoming stationary flow.
This proves irreducibility.

For any \(v\), the mean over exterior and count of the squared
oscillation on each fibre is bounded by the sum of adjacent squared
differences in its window times a fixed constant. Indeed any two
states are joined by a bounded adjacent word in that fibre, and its
conditional uniform measure gives each state at least a fixed
positive mass. Summing over windows, the result is bounded by
\(C\cE_G(v)\) and by \(C\cE_{G_0}(v)\). Subtracting both fibre
means when pairing with \(H_i\), and applying Cauchy--Schwarz to the
oscillations, gives
\begin{equation}\label{eq:sector}
 |\langle u,(G-G_0)v\rangle_\pi|
 \le C\sqrt{\cE_{G_0}(u)\cE_G(v)}.
\end{equation}
It also holds with the energies exchanged. This equal-drift
calculation is the fixed-count, occupation version of the local
sector comparison in Peng~\cite[Lemma 3.1, (3.2)--(3.4)]{Peng},
which we have proved here.

\subsection{Contraction and test increments}

Pair Duhamel's formula
\(P_t-Q_t=\int_0^t Q_{t-s}(G-G_0)P_s\,ds\) with \(u,v\).
Since \(\cE_{J^*}=\cE_J\), the integrated energies of \(Q_{t-s}^*u\)
and \(P_sv\) are half their squared norm drops. Applying
\eqref{eq:sector} and Cauchy--Schwarz in time gives
\[
 |\langle u,(P_t-Q_t)v\rangle_\pi|
 \le C\sqrt{\big(\|u\|_2^2-\|Q_t^*u\|_2^2\big)
             \big(\|v\|_2^2-\|P_tv\|_2^2\big)}.
\]
Taking the supremum over unit \(u\) gives
\begin{equation}\label{eq:duhamel}
 \|(P_t-Q_t)v\|_2
     \le C(\|v\|_2^2-\|P_tv\|_2^2)^{1/2}.
\end{equation}
For \(s_*=C_b n^{3/2}\), the TASEP mixing theorem
\cite[Theorem 1.1]{SchmidSly} at tolerance \(1/16\) bounds the
absolute row sums of \(Q_{s_*}-\Pi\) by \(1/8\), where \(\Pi\)
averages under \(\pi\). The absolute column sums are at most two
by stationarity and uniformity. Schur's bound gives operator norm at
most \(1/2\). For centered unit \(v\),
\(z=\|P_{s_*}v\|_2\le 1/2+C\sqrt{1-z^2}\) by
\eqref{eq:duhamel}. Hence \(\|P_{s_*}-\Pi\|_{2\to2}\le\rho<1\)
for a fixed \(\rho\). The same bound holds for the adjoint.

For a stationary trajectory with semigroup \(S\), put
\(\Delta_S(v)=\E[(v(X_t)-v(X_0))^2]\) at the time in question.
The identity
\[
 \|v\|_2^2-\|S_tv\|_2^2
    =\Delta_S(v)-\|v-S_tv\|_2^2
\]
also holds for the adjoint with the same \(\Delta_S\). Since
\(\Delta_S(v)=2\langle v,v-S_tv\rangle_\pi\), the bilinear
Duhamel bound with \(u=v\) gives
\begin{equation}\label{eq:increments}
 |\Delta_P(v)-\Delta_Q(v)|
   \le C\sqrt{\Delta_P(v)\Delta_Q(v)},\qquad
 \Delta_P(v)\le C'\Delta_Q(v).
\end{equation}
If \(\Delta_Q(v)=0\) the first inequality forces \(\Delta_P(v)=0\).
Otherwise divide by \(\Delta_Q(v)\) and apply the quadratic inequality
to \(\sqrt{\Delta_P(v)/\Delta_Q(v)}\).
The last inequality follows by solving the quadratic for
\(\sqrt{\Delta_P(v)/\Delta_Q(v)}\) when the denominator is
positive, and directly when it vanishes.

\subsection{An entropy-paid endpoint inequality}

For a law \(\mu\) on \(\Omega_n\) let \(\calH(\mu)=D(\mu\Vert\pi)\).
Let \(d_{\rm sw}\) be half the Hamming distance, equivalently the
number of arbitrary particle--hole transpositions needed. For any
real \(h\) that changes by at most one per such transposition,
we claim
\begin{equation}\label{eq:endpoint}
 \E_{\mu P_T}h
 \le \E_\mu\log(Q_Te^h)+C\big[\calH(\mu)-\calH(\mu P_T)\big].
\end{equation}

To prove this, set \(f_s=d(\mu P_s)/d\pi\) and
\(z_s=\log Q_{T-s}e^h\). Each TASEP attempt sorts its two bits.
The sorted pair is determined by its particle count, and two
sorted pairs have Hamming distance equal to the difference of
their counts. Common clocks are thus Hamming nonexpanding.
The pathwise ratio bound for \(e^h\) from two starts one swap
apart transfers to their expectations. In particular \(z_s\)
has the same one-swap bound as \(h\). The logarithmic backward
equation follows by differentiating \(e^{z_s}\)
(cf.\ \cite[Appendix B, equations (BKE) and (HJE)]{GaoLiuTse}).
With \(q(x,y)=G_0(x,y)\) for \(x\ne y\) and
\(\nabla z=z_s(y)-z_s(x)\), it gives
\begin{align*}
 \frac{d}{ds}\langle f_s,z_s\rangle_\pi
   &=\langle f_s,(G-G_0)z_s\rangle_\pi\\
      -\sum_{x\ne y}\pi(x) f_s(x)q(x,y)
             (e^{\nabla z}-1-\nabla z).
\end{align*}
The last sum dominates a fixed positive multiple of its version
with \((\nabla z)^2\), since \(|\nabla z|\le1\). On one fibre
put \(M=\max f_s\), \(a=\osc\sqrt{f_s}\), \(w=\osc z_s\).
The local pairing in conditional uniform units is bounded by
\(C\sqrt M\,a w\) by the two balances and
\(\osc f_s\le2\sqrt M\,a\). If \(\min f_s<M/2\), then
\(M\le Ca^2\), and \(w\) is bounded by the fibre diameter.
If \(\min f_s\ge M/2\), Young's inequality bounds the pairing
by \(C_\gamma a^2+\gamma M w^2\). Each adjacent edge of the fibre
has a right orientation. Its departing value is at least \(M/2\),
so by connectivity \(Mw^2\) is bounded by a fixed multiple of
the conditional quadratic sum over right edges in the window.
The zero fibre contributes zero. Bounded overlap allows a fixed
small \(\gamma>0\) to absorb all these quadratic terms.

For \(s>0\), irreducibility gives \(f_s>0\) and
\[
 -\frac{d}{ds}\calH(\mu P_s)
  =\sum_{x\ne y}\pi(x)G(x,y)
     \big[f_s(x)\log(f_s(x)/f_s(y))-f_s(x)+f_s(y)\big].
\]
For positive \(u,v\), the difference between
\(u\log(u/v)-u+v\) and \((\sqrt u-\sqrt v)^2\) is
\(2u(r-1-\log r)\ge0\) with \(r=\sqrt{v/u}\). The fibre energy bounds
control the sum of the remaining \(a^2\) terms by this
dissipation. Integrating and taking the limit at zero by
finite-state continuity proves \eqref{eq:endpoint} for every
\(\mu\).

One endpoint test will be used twice. For a density \(f\) put
\begin{equation}\label{eq:envelope}
 g(y)=\max_{z\in\Omega_n} f(z)n^{-4d_{\rm sw}(y,z)}.
\end{equation}
This is the distance regularization of
\cite[Section 2, definition preceding Lemma 2.2]{TikhomirovYoussef}
on the swap graph. It satisfies \(g\ge f\), \(g>0\), and
\(\log g\) has swap increments bounded by \(4L\).
At most \(n^{2j}\) rows are distance \(j\) from a given row.
Replacing the maximum by a sum and using uniformity yields
\(\E_\pi g\le\sum_{j\ge0}n^{-2j}\le2\).

\section{Geometry of the reference diagrams}\label{sec:geometry}

Throughout this section the right clocks have rate one. Represent a
row by heights \(x_i-x_{i-1}=-\eta_i\), with
\(x_{i+n}=x_i-N\) on the lift of a ring row of count \(N\).
A height satisfying these slope constraints is called legal. A right
attempt at cut \(i\), between sites \(i\) and \(i+1\), replaces
\(x_i\) by \(\min(x_{i-1},x_{i+1}+1)\) and preserves legality.
It adds one at a successful jump. On the ring we apply the update
at all periodic copies. Unrolling minima gives paths traced from
target to source through the arrow times. At a clock on the
current cut, a path must step to one of its neighbors, adding
cost zero for the left neighbor and one for the right. At other
clocks it stays. We call these raw paths and keep all ties.
A piece of an attaining path is itself attaining between its
output and the actual row at the start of that piece. The paths
are finite at fixed cuts and times. For any of the \(2^d\)
step strings starting at a prescribed cut, the clock labels for its
first \(d\) steps are determined. The expected number of ordered
arrow lists with these labels in duration \(v\) is \(v^d/d!\).
This uses Poisson factorial moments for repeated labels, so it also
applies on the periodic lift. The probability of a branch of depth
at least \(d\) is at most \((2v)^d/d!\). In particular a fixed
finite line window at any fixed time has finite backward dependence
almost surely. To see Bernoulli product stationarity on the line,
couple its input bits and arrows in a growing window with those of
a larger product ring. The depth bound makes the finite set of line
occupations agree with the ring occupations with probability tending
to one. On the ring the product law is invariant as a mixture of
uniform count laws.

Use \(F\) for the forward map of a diagram and \(R\) for the
map that reverses the clock order and updates by
\(z_i\leftarrow\max(z_{i-1}-1,z_{i+1})\). This is the
left TASEP update in the reverse direction of time.
For legal heights the single-clock inequalities \(F(x)\ge z\)
and \(x\ge R(z)\) both reduce to \(x_h\ge z_h\) off the
updated cut. Indeed the two neighboring inequalities imply
\(\min(x_{i-1},x_{i+1}+1)\ge z_i\) by legality of \(z\),
and \(x_i\ge\max(z_{i-1}-1,z_{i+1})\) by legality of \(x\).
Composition gives the adjunction on the diagram.
For a source cut \(i\) let \(W(j,i)\) be the forward height at
\(j\) from the upper wedge \((i-\cdot)^+\). Then
\begin{equation}\label{eq:wedges}
 F(x)_j=\min_i\{x_i+W(j,i)\},\qquad
 R(z)_i=\max_j\{z_j-W(j,i)\}.
\end{equation}
For the first formula, express \(x\) as the envelope of upper
wedges through each cut and use preservation of minima. A raw
attaining source gives an attaining wedge since its wedge
majorizes the input and can use the same path. For the second
formula, apply the adjunction to \(x=(i-\cdot)^++c\) and
\(z=-(\cdot-j)^+\). Each inequality reduces, by legality,
to its value at the base of the respective wedge. Thus
\(R(-(\cdot-j)^+)_i=-W(j,i)\). Expansion in lower wedges and
preservation of maxima gives the result, and a reverse raw
attaining source gives an attaining lower wedge. These arguments
apply on the periodic lift and on the line by finite dependence
at the cuts under consideration. For \(i<k\) the wedge from \(k\)
has larger occupations than the wedge from \(i\). Sorts preserve
occupation order, so \(W(j,i)-W(j,k)\) is nondecreasing in \(j\).

\subsection{Stationary current and tilted source bounds}\label{sec:tilts}

Write \(\phi(p)=p(1-p)\). Let \(J_v\) be the rate-one
stationary line current at a fixed cut under Bernoulli density
\(p\). The Landon--Sosoe estimate gives
\begin{equation}\label{eq:tail}
 \Prob\{|J_v-v\phi(p)|>u\}
 \le C e^{-c u^{3/2}/\sqrt v}
       +C e^{-c u^2/(1+|1-2p|v)},\qquad v^{1/3}\le u\le v,
\end{equation}
with constants uniform for \(p\) in a compact interior interval.
We specify the version needed here. In \cite[Theorem 2.4,
(2.12)]{LandonSosoe} use the fixed spatial cut and reflect the
left-drift convention. For uniform constants use their
Theorem 2.3, (2.6), with Assumption 2.2 and the continuous-time
degeneration in Corollary 7.2 and Section 7.2, (7.5)--(7.7).
With vertex parameters \((\delta,\delta q)\),
\(0<q\le1/2\), the two bounds in Assumption 2.2(i)--(ii)
can be taken as \(1/3\) and \(1/2\) for small \(\delta\).
The boundary parameters stay in a common interior interval
by their (2.3) with \(b_2=p\). With \(\kappa=(1-\delta)/(1-\delta q)\)
and \(x=y=\lfloor v/\delta\rfloor\), write \(d=1-\kappa\).
Their (2.3) and (2.5) give exactly
\[
 b_1=\frac{(1-d)p}{1-pd},\qquad x_0=\frac{y(1-d)}{(1-pd)^2},
 \qquad x-x_0=yd\,\frac{1-2p+p^2d}{(1-pd)^2}.
\]
Thus \(yd\to v(1-q)\), the absolute offset tends to
\(v(1-q)|1-2p|\), and the mean
\(y(b_1-p)=-yd\,p(1-p)/(1-pd)\) tends to the negative of the
rightward mean at drift \(1-q\).
Pass first at fixed \(v,p,q\)
with a constant slack in the threshold, and then send
\(q\downarrow0\) by fixed-time clock coupling on finite
intervals and the ordered path bound. Bounded time or bounded
tail exponents can be absorbed into \(C\). This yields
\eqref{eq:tail} at rate one. A left attempt in reverse time
decreases the height by one on a successful jump. Its height
change is therefore centered at \(-v\phi(p)\) with the same bounds.

Here is a scale consequence, used with several fixed constants.
Take \(1\le M\le n\), \(0<a\le a_0\), \(Ma^2\ge L^3\),
\(|p-1/2|\le C_0a\), and \(0\le v\le C_1M/a\).
All densities used are in a compact interior interval.
For any fixed \(\epsilon>0\) the stationary change at a cut
is within \(\epsilon Ma\) of its mean outside probability
\begin{equation}\label{eq:scaleerr}
 n^C\exp(-cMa^2).
\end{equation}
Indeed both powers in \eqref{eq:tail} are bounded below by
\(cMa^2\) at this threshold and
\((Ma)/v^{1/3}\gtrsim (Ma^2)^{2/3}\).
When \(v\) is comparable to the threshold, decrease the
threshold by a fixed factor to apply \eqref{eq:tail}. For
\(v<\epsilon Ma/4\) the cut clock bounds the positive
current and its Poisson tail suffices. Also, the error of a
stationary Bernoulli count on any fixed interval of length
\(d\) is at most \(\epsilon a(M+d)\) with this probability
bound by Hoeffding's inequality. At a prescribed anchor the
bounds hold at all distances by summing
\(C\exp[-c a^2(M+d)]\) in \(d\).
All polynomial unions below retain \eqref{eq:scaleerr}.

For a stationary forward line input, every attaining wedge
source \(i\) to cut \(j\) satisfies the following bound outside
the error probability \eqref{eq:scaleerr}.
\begin{equation}\label{eq:source}
 |i-j+(1-2p)v|\le\gamma M
\end{equation}
Here \(\gamma>0\) can be any fixed constant. Anchor independent product starts
at densities \(p,p\pm h\) at cut \(j\) and use the same
arrows, where \(h=\lambda a\). An attaining term at \(i\)
for the density \(p\) row is a competitor on the two other
starts. For the \(p+h\) row, the output difference is at most
\(-h(i-j)+O(\epsilon a(M+|i-j|))\) by this competitor and the
count bounds. The current estimates give the same difference as
\(h(1-2p)v-h^2v+O(\epsilon Ma)\). Using \(p-h\) as well gives
\[
 h|i-j+(1-2p)v|\le h^2v+C\epsilon a(M+|i-j|).
\]
Since \(a v\le C_1M\), first take \(\lambda\) small, then
\(\epsilon\) small compared with \(\lambda\), and absorb the
term containing \(|i-j+(1-2p)v|\). For the reverse maximum
at cut \(i\), let \(q\) be any maximizing terminal cut and anchor
the three terminal product rows at \(i\). Evaluation at \(q\) gives
a lower bound \(-h(q-i)+O(\epsilon a(M+|q-i|))\) for the difference
at density \(p+h\). The mean height change in reverse has the
opposite sign. The two tilts now give \(|q-i-(1-2p)v|\le\gamma M\).
Each comparison applies to all attaining cuts on the same event.

For stationary raw paths, use a deterministic time grid of mesh at
most one and apply the source bound from each grid time to the fixed target,
using the stationary intermediate row, independent of the arrows
still to be applied in the direction of evolution. This includes
the reverse process with its own direction of evolution. Between grid
points the probability of \(\lfloor\gamma M\rfloor\) steps
from any cut in a specified chart is bounded by a polynomial
times \(2^{\lfloor\gamma M\rfloor}/\lfloor\gamma M\rfloor!\).
Indeed the grid needs only polynomially many intervals,
and before a path exits the chart its step sequence starts
from a cut in a bounded enlargement of it. Since \(M\ge L^3\)
for large \(n\), this error is absorbed in \eqref{eq:scaleerr}.
Thus such a path lies in a tube within a fixed small multiple
of \(M\) of the characteristic at all times, by decreasing
\(\gamma\) in the grid tests.

\subsection{Locality from a terminal count test}\label{sec:locality}

Let a target cell of length at most \(M\) have a chart containing
it and a buffer of at least \(4M\) on each side, injective on
the ring. Fix \(C_0\). There are small constants \(c_0,\epsilon>0\)
such that for \(v\le c_0 M/a\) an arrow test, with independent
auxiliary data and failure probability \eqref{eq:scaleerr},
has the following implication. For \(|p-1/2|\le C_0a\), if
the actual terminal heights satisfy
\begin{equation}\label{eq:terminal}
 |y_u-y_w+p(u-w)|\le\epsilon Ma
 \quad\text{for all cuts }u,w\text{ in the chart},
\end{equation}
every attaining raw path to the cell stays within \(M\) of its
target. The test uses chart arrows and independent auxiliary data.
The implication holds simultaneously for arbitrary inputs.

Write \(x_s\) for the actual height field at time \(s\), so \(x_v=y\).
Extend the chart arrows to the line independently.
Apply the ordered step bound to each unit grid interval in
the chart, excluding paths of at least \(M/12\) steps there.
If a backward path from \(j\) goes beyond distance \(M\),
there is a grid time \(s\) at which its cut \(i\) is at
distance in \([M/3,2M/3]\) from \(j\), with the suffix
to \(j\) inside the chart. In fact use the first backward
crossing of distance \(M/2\) and the preceding grid observation
in the backward traversal. The step test bounds the distance
between the two observations. Put \(w=v-s\). At time \(v\),
take a product row \(z\) of density \(p\) and another \(z'\)
of density \(p'=p-a\operatorname{sgn}(j-i)\), both anchored
at \(i\). The reverse map below uses just the duration \(w\).
By \eqref{eq:source} and the tube bound a maximizing raw
path for \(R(z)_i\) stays in the chart and ends at a cut
\(q\) within \(M/4\) of \(i\), taking \(c_0\) small.
The adjunction on the true diagram and evaluation on this
local reverse path give
\[
 x_s(i)\ge y_q-z_q+R(z)_i
             \ge y_i-w\phi(p)-C\epsilon Ma.
\]
For the actual forward suffix let \(d\) be its cost.
Testing the upper wedge through \(i\) on the extension shows
\(W(j,i)\le d\). Thus \eqref{eq:wedges} and the count and
current estimates at \(p'\) give
\begin{align*}
 x_s(i)=y_j-d
   &\le y_j-z'_j+R(z')_i\\
   &\le y_i-a|j-i|-w\phi(p')+C\epsilon Ma.
\end{align*}
The line tests use tolerances at most \(\epsilon\), and their
constants in the probability bound may depend on it.
The flux difference contributes at most
\((2C_0+1)c_0 Ma\). Choose \(c_0\) and then \(\epsilon\)
small to contradict \(|j-i|\ge M/3\).
For a fixed chart take the intersection of the tests over its
possible target cuts, grid times, annulus cuts, and both tilt signs.
The number of tests is polynomial in \(n\). The two terminal
comparators and their extensions can be sampled in advance for
each test. Only the count hypothesis \eqref{eq:terminal} is checked
on the actual row. Thus the implication is simultaneous for all
starts and applies even when the terminal row is selected using
the arrows. The same argument works for an actual line
trajectory using that chart, and for left attempts with the
reflected conventions.

We next transfer the tilted current and source bounds to product
rows on the ring at scale \(M=n\), for \(na^2\ge L^4\).
Take \(M'=\lfloor n/32\rfloor\) in the locality argument around a
fixed cut and split any duration \(v\le C_1 n/a\) into a fixed
number of pieces of duration at most \(c_0M'/a\).
For each deterministic piece extend its starting chart bits and arrows to
an independent exterior on the line. Under the reference law the ring
row at the start of the piece is product and independent of the future
arrows, so this extension has the stationary line law. The ring and line
starting chart heights can be aligned at the target cut.
Both terminal rows satisfy \eqref{eq:terminal} except with
probability \eqref{eq:scaleerr} at scale \(n\), by product
stationarity on the ring and line and Hoeffding's inequality.
The restricted raw minima
are identical on the chart, and locality makes each one the
unrestricted value. Summing the line current estimates over
the fixed number of pieces gives the ring bound with any
fixed prescribed accuracy \(\epsilon na\). The reverse ring
current uses the reflected argument. For counts on the lift
split an interval into complete periods and a remainder,
using Bernoulli bounds for the full-period count and for all
remainders at accuracy \(\epsilon na/2\). A bound at length \(d\)
then follows by adding the full-period error once per period and
the remainder error once, within \(\epsilon a(n+d)\).
The same tilt argument in \eqref{eq:wedges} now proves
\eqref{eq:source} on the ring for stationary product starts
and reverse stationary product terminal rows, at \(M=n\).
The ordered factorial bound controls steps on the periodic lift.

\subsection{Atypical intervals under all starts}\label{sec:bracket}

An interval is regular if every subinterval of length \(d\)
has count within \(L^4\sqrt d\) of \(d/2\).
For any deterministic time in \([n^{3/2},2n^{3/2}]\) and
any fixed disjoint family of intervals, let \(N\) be the
maximum over all half-filled inputs of the number of
irregular intervals at that time. Under the rate-one
Poisson law \(\calR\),
\begin{equation}\label{eq:irregular}
 \E_{\calR} e^N\le C.
\end{equation}
The bound extends with a fixed rescaling of the exponent
to families of bounded overlap that can be colored into
a bounded number of disjoint subfamilies.

First prove a bracket using \(a=L^2/\sqrt m\),
\(L^8<m\le n\), and time \(n/a\). The ring source bound
at \(M=n\) holds with error \(n^C e^{-cna^2}\).
For any half-filled row \(x\), consider an attaining raw
origin \(i\) to \(j\) at time \(n/a\), hence an attaining
wedge origin. If \(i<j-5n\), take \(k=i+n\) and an
independent reverse stationary terminal row \(z\) at density
\(1/2-a\). By \eqref{eq:source} a reverse maximizing cut
\(q\) for \(R(z)_k\) is within \(n/4\) of \(k+2n\), so
\(q<j\). The wedge order gives
\[
 -n/2=x_k-x_i
 \ge W(j,i)-W(j,k)\ge W(q,i)-W(q,k)
 \ge R(z)_k-R(z)_i=-N_z>-n/2.
\]
Here \(N_z\) is the total count and the strict bound holds
except with the same error by Hoeffding. The last weak
inequality uses evaluation at \(q\) in the maximum for \(i\).
If \(i>j+5n\), take \(k=i-n\) and density \(1/2+a\).
Now \(q>j\), the wedge difference is nonincreasing, and the
same comparison gives
\[
 n/2=x_k-x_i\ge W(j,i)-W(j,k)\ge W(q,i)-W(q,k)
       \ge R(z)_k-R(z)_i=N_z>n/2.
\]
Only \(n\) residue classes of endpoints need testing for each
reverse process since the clocks and slopes are periodic.

The forward reference rows started in independent product laws
at \(1/2\pm5a\) have sources within \(n/4\) of
\(j\pm10n\), respectively. A path to \(j+1\) of the low
comparator crosses the actual path to \(j\), by opposite
ordering of sources and targets. Two forward paths that
cross have a common cut at a common time. At an update both
can move into the updated cut, and they cannot move in
opposite directions past each other. Let \(c_j\) and \(c_{j+1}\)
be the costs of the actual suffix to \(j\) and the low comparator's
suffix to \(j+1\) after a meeting. Evaluating the low suffix on
the actual row gives an increment at most \(c_{j+1}-c_j\).
Evaluating the actual suffix on the low row gives its increment
at least \(c_{j+1}-c_j\). This gives
\(F(x)_{j+1}-F(x)_j\le F(\mathrm{low})_{j+1}-F(\mathrm{low})_j\).
For the high comparator use its path to \(j\) against the
actual path to \(j+1\) to reverse the slope inequality.
Thus all actual rows lie between the low and high occupation
rows in coordinatewise order on the success event.
Common sorts preserve the bracket thereafter.
The bracket time satisfies \(n/a\le n^{3/2}/L^2\), and each
comparator separately is a stationary product row before
any restriction to success.

For the tail \(N\ge k\), set \(m=\min(n,\lceil2n/k\rceil)\).
At least \(\lceil k/2\rceil\) of \(k\) disjoint irregular
intervals have length at most \(m\), since their lengths sum to
at most \(n\). If \(m\le L^8\)
these intervals cannot be irregular. Otherwise the
bracket fails with probability at most
\(n^C\exp(-ckL^4)\), since \(na^2\ge c kL^4\).
On success, at least \(\lceil k/4\rceil\) of the short
witnesses occur in one comparator with count deviations
exceeding \(L^4\sqrt d/2\) around its own mean.
Indeed the shift of the mean on length \(d\le m\)
is at most \(5ad\le5L^2\sqrt d\).
These witnesses are disjoint because they lie in disjoint parent
intervals. There are at most \(n^3\) choices of a listed witness
(parent interval, first cut, and length). In the unrestricted product
law a union over their lists costs at most
\(2(n^3 e^{-cL^8})^{\lceil k/4\rceil}\), using
independence and Hoeffding. This bounds the tail of the
supremum, since the bracket and the witnesses do not
require enumerating inputs. Summing the two tail bounds
against \(e^k\) gives \eqref{eq:irregular}.
For a bounded coloring apply H\"older to the counts from
each color.

We use the entropy inequality in the form
\begin{equation}\label{eq:entineq}
 \E_{\mathcal A}V
 \le \lambda^{-1}\big[D(\mathcal A\Vert\calR)
                           +\log\E_{\calR}e^{\lambda V}\big],
 \qquad \lambda>0.
\end{equation}
It follows by comparison with the exponentially tilted
reference law. Thus the expected irregular count under
an arrow law of entropy cost \(K\) is at most \(C(1+K)\).
Auxiliary data can be generated from independent seeds added
to both laws at zero entropy cost. In particular the cost
bound applies when the input row depends on the arrows.

\subsection{A first moment for middle cuts}\label{sec:contacts}

Consider a cell of length at most \(m\) with a chart formed by
adding buffers of width \(40m\), where
\(L^{40}\le m\le\lceil n/256\rceil\). Its collar is the cell
with buffers of width \(m\), including boundary cuts.
Put
\[
 a=L^8/\sqrt m,\qquad \tau=c_*m/a,\qquad
 d_0=\lfloor m/L^{24}\rfloor .
\]
Choose \(c_*\) so that a duration \(2\tau\) fits the locality
test at \(p=1/2\). On a regular terminal chart and outside the
negligible locality failure, every attaining path to the cell
lies in the collar. Indeed \(L^4\sqrt{81m}=o(ma)\).

We give a test for the middle cuts of those paths. It can also
be used in any shorter trial of duration \(2c_*m/a'\)
inside this slab, with \(a'=ra\) and
\(1\le r\le\lceil L^2\rceil\). Assume for the geometric
implication that the portion of the actual path across the
trial lies in the collar. Extend chart arrows to the line.
Use an independent two-class stationary pair for the forward
first half of the trial, and another for the reverse second
half. Their low and high occupation densities are
\(u=1/2-\theta\) and \(s=1/2+\theta\) with
\(\theta=4a'/c_*\). At the trial midpoint denote the
low and high bits of the forward and reverse pairs by
\((D_F,S_F)\) and \((D_R,S_R)\), respectively. The pairs are
independent in the reference law by the disjoint time halves
and independent seeds. The forward low sources are displaced
to the left by \(8m\), the forward high to the right by
\(8m\), each to within \(m/4\) by \eqref{eq:source}.
The reverse high sources are to the left, and the reverse low
to the right, by the same amounts. The tube estimate keeps the
comparison paths inside the chart. These statements hold
simultaneously for all midpoint cuts in the collar extended
by \(d_0\), with negligible failure probability. In applying
\eqref{eq:source}, the constant in the density restriction is
fixed after choosing \(c_*\), and \(m(a')^2\ge L^{16}\).

If an actual attaining path has middle cut \(i\), then for
all \(1\le d\le d_0\),
\begin{equation}\label{eq:contacts}
 \sum_{i<h\le i+d}(S_R(h)-D_F(h))\ge0,qquad
 \sum_{i-d<h\le i}(S_F(h)-D_R(h))\ge0 .
\end{equation}
For \(l=i+d\), the forward low path to \(l\) crosses the
actual first-half path to \(i\), by the source displacements
and confinement of the actual portion. The suffix comparison
bounds the actual middle height difference \(x_l-x_i\) above by
the forward low increment. On the second half use the reverse
high path from \(l\) toward its source in the terminal row,
which crosses the actual second-half path by the reverse
displacement. Let \(z\) denote the reverse height field and
\(\Delta=x-z\) on that half. In increasing time, \(\Delta\)
is nondecreasing along the actual path. Indeed at its move
\(h\to k\) into an updated cut,
\(x_k^+=x_h^-+\mathbf 1_{\{h=k+1\}}\), and legality gives
\(z_k^+\le z_h^++\mathbf 1_{\{h=k+1\}}\).
The reverse path in increasing time satisfies the opposite
monotonicity. At its step \(k\to h\),
\(z_k^-=z_h^+-\mathbf 1_{\{h=k-1\}}\) and legality gives
\(x_k^-\ge x_h^--\mathbf 1_{\{h=k-1\}}\).
These latter inequalities also give
\(\Delta_k^-\ge\Delta_h^-\) if the two paths exchange
positions at one arrow without a common vertex. In this case the
actual path enters \(k\) from \(h\), and the reverse path leaves \(k\)
for \(h\), so the inequality compares their pre-arrow values.
At a common vertex the two evaluations of \(\Delta\) coincide. In either case the
monotonicities propagate the comparison back to the midpoint.
Thus \(\Delta_i\le\Delta_l\), giving
the reverse high increment as a lower bound for \(x_l-x_i\).
It follows that
\(-\sum_{i<h\le l}S_R(h)\le x_l-x_i
  \le-\sum_{i<h\le l}D_F(h)\).
For \(l=i-d\), the forward high and reverse low paths cross
for the same ordering reason, giving
\(\sum_{l<h\le i}D_R(h)\le x_l-x_i\le\sum_{l<h\le i}S_F(h)\).
This proves both tests, including ties.

Under the unrestricted reference law the Ferrari--Martin
representation \cite[(2.2)--(2.5) and Theorem 2.1]{FerrariMartin}
identifies each pair at the middle with departures and potential
services of a stationary queue. Arrivals and services are
independent Bernoulli lists of parameters \(u,s\), with same-site
arrival available. Departures are Bernoulli product of density
\(u\). The two projections are first-class particles alone and
all particles together. A two-class arrow acts as the common sort on
these projections. The queue scans right in left TASEP, and left after
reflection for right TASEP. In its scan direction the next queue length
is the positive part of the old length plus the arrival minus the
potential service. The stationary length is determined by the bits
already scanned, because the arrival rate is below the service rate.
At a deterministic \(i\), the
reverse departures on the left, including site \(i\), depend
only on arrivals and services there. The reverse services on the
right are independent of these arrivals and services. The forward
departures on the right and forward services on the left satisfy the corresponding
independence. Together with independence across time halves,
the four lists in \eqref{eq:contacts} at this cut are independent.
This calculation precedes any localization test or choice
of cut.

For each inequality the probability of survival through \(d_0\)
is at most \(C/\sqrt{d_0}\). At fair parameters, the difference
walk has increments \(-1,0,1\) with symmetric signs. Reflection
after the first visit to \(-1\) shows that the probability of
nonnegative partial sums through step \(d_0\) is the sum of
the endpoint masses at zero and one. Both are
\(O(d_0^{-1/2})\) by the binomial convolution. For the given
biased pair of lists, restricting each fair count deviation to
at most \(L^2\sqrt{d_0}\) bounds the log likelihood ratio by
\(C(\theta L^2\sqrt{d_0}+\theta^2d_0)=O(1)\).
The excluded count events under the biased law have probability
\(Ce^{-cL^4}\), since \(\theta\sqrt{d_0}=O(L^{-2})\).
There are \(O(m)\) candidate cuts in the collar and the two
survivals multiply at each fixed cut. The expected number
passing \eqref{eq:contacts} is at most \(Cm/d_0\le CL^{24}\).
In particular, a \emph{crowded} test, meaning more than
\(L^{28}\) candidates, has probability at most \(CL^{-4}\).
This estimate makes no independence assertion about different
cuts. Both the candidate list and the comparison localization
test use the trial arrows in the chart and independent seeds.

\section{A reference moment for worst starts}\label{sec:redraw}

Let \(\calR\) now be the rate-one Poisson law on the ring through
\(T_*=2n^{3/2}\). Give the diagram any law with entropy
\(K\) relative to \(\calR\). The actual right evolution \(Y\)
may start from a half-filled row selected using the diagram.
We show that for some polylogarithmic \(B_0>1\),
\begin{equation}\label{eq:redrawgoal}
 D(\mathcal L(Y_{T_*})\Vert\pi)\le B_0(1+K).
\end{equation}
The proof redraws portions of a second row on a sequence of
nested partitions. First we bound the probability of the
constraints on one redraw.

\subsection{Ordered fair bridges}

In a regular interval prescribe equality with the actual
height at both ends and at \(r\) given internal cuts, and
require the new legal height to lie above the old height
throughout. With the first height anchored, independent fair
bits meet these constraints with probability at least
\(\exp[-C(1+L)^C(1+r)]\).

To prove this, work in each gap between consecutive prescribed
cuts. In centered heights, formed by adding half the cut
coordinate, steps are \(\pm1/2\) and the old increments
over length \(l\) are bounded by \(H\sqrt l\), \(H=L^4\).
Set \(u_0=\lceil(10^4H)^2\rceil\) and copy the old gap
at cost \(O(u_0)\) if the gap length is below \(16u_0\).
Otherwise add subdivision nodes measured from each endpoint
at distances \(u_0,2u_0,4u_0,\ldots\), through the
last distance at most one quarter of the gap. At each node
of distance \(u\) raise the old height by
\(\lceil100H\sqrt u\rceil\), preserving the height lattice.
The end increments are feasible since they have absolute
value at most \(102H\sqrt{u_0}<u_0/2\).
For each interior segment of length \(l\), both endpoints
have distance at least \(l/6\) from the nearer original
gap end, and each distance is at most \(2l\).
The centered increment is at most \(500H\sqrt l\le l/4\).
At any interior cut the chord through the old endpoints is
at worst \(H\sqrt l\) below the old path, by taking the convex
combination of the two endpoint increment bounds. Raising both
endpoints by at least \(100H\sqrt{l/6}\) gives clearance at
least \(10H\sqrt l\). On the end segments the maximal legal
bridge is the pointwise minimum of the two upper bounds given
by the endpoints and the step size \(1/2\). It is achieved by
taking all up steps first. Since the new endpoints dominate the
old ones, this bridge also dominates the old path. Prescribing
the two end bridges costs \(O(u_0)\).

On an interior segment the prescribed increment costs
\(O(H^2+\log n)\) in negative log probability by Stirling's
bounds for the binomial mass. Given that increment, use
Bernoulli bits with mean equal to the prescribed fraction
of up steps and condition on their total. The increment
fraction lies in \([1/4,3/4]\). The conditioning event has
probability at least \(c/\sqrt l\). Hoeffding and a union
over the intermediate cuts give probability at most
\(Cl^{3/2}e^{-cH^2}\) for a deviation above \(H\sqrt l\)
from the chord in absolute value. Thus at least half the
bridges stay above the old height. There are \(O(1+L)\)
segments per gap. Independence on the gaps proves the stated
cost.

\subsection{Disagreement counts}

Partition the ring into \(256\cdot2^j\) cells at level
\(j\) by rounding down the equally spaced cut locations.
Write \(m_j=\lceil n/(256\cdot2^j)\rceil\), and let \(J\)
be the first level with \(m_J<L^{40}\). At each level
\(j<J\) allocate a successive interval
\([t_j,t_{j+1}]\) of duration \(\tau_j=c_*m_j^{3/2}/L^8\),
ending the last at \(t_J=T_*\).
The sum of the durations is \(O(n^{3/2}/L^8)\) and
\(t_j-\tau_j>n^{3/2}\). Use the full trial in
Section~\ref{sec:contacts} on \([t_j-\tau_j,t_{j+1}]\),
with targets the level-\(j\) cells including their endpoint
cuts. A target is exceptional if its chart is irregular at
\(t_{j+1}\), or its confinement or comparator localization
test fails. A target is good if it is neither exceptional
nor crowded.

Start a comparison row \(Z_0\) at \(t_0\) with independent
fair bits. At time \(t_j\), select the input blocks of
level \(j\) where \(Z_j\) differs somewhere from
\(Y_{t_j}\). Keep the other blocks. Redraw the selected
blocks from independent fair bits subject to the following
constraints. Match the actual count on each selected block
and bisect it in the nested tree until each resulting piece
is regular, prescribing equality at its boundary cuts.
Continue the nested bisection if needed down to single bits.
Require the redrawn heights to stay above the actual heights
and to agree at all attaining middle cuts for good targets
that fall in the selected blocks. Equality at an existing
boundary cut takes no additional constraint. The ordered
bridge bound shows that every redraw has positive probability.
Then apply the actual arrows on \([t_j,t_{j+1}]\) to get
\(Z_{j+1}\). At level \(J\) copy the remaining differing
blocks exactly.

Choose a common lift origin at a block boundary before each advance.
Because every block has the actual count after the refill, its
boundary heights agree with the actual boundary heights by summing
increments from that origin. In particular the two lifts have the
same period loss. The unselected blocks already have the actual bits,
so their heights agree throughout. This gives global height order
after the refill and agreement everywhere that a pin was imposed.
Height order gives a lower bound by the actual output height
at every target cut. At a good target one can evaluate an
actual attaining suffix from a matching pin to get the same
upper bound. Such a suffix belongs to an attaining path on the
full trial by adjoining an attaining prefix for the actual
row. This covers both cuts needed for every target bit. At a
nonexceptional crowded target, the same conclusion holds if
no selected input block meets its collar, since then all
possible attaining middle heights in the collar already agree.
This is the propagation restriction needed at crowded targets.

Build a directed graph of potential targets at levels \(0\)
through \(J-1\). A level-\(j\) target has an edge to a
level-\(j+1\) target if its cell meets the latter's input
collar, allowing shared boundary cuts. The out-degree is
bounded because the cell widths at adjacent levels are
comparable. Use all first-level cells and all exceptional
cells as available roots. Here the first level is level zero.
Include all targets where the actual output and comparison
bits differ. Any included target away from the roots must
be crowded and have an included predecessor. Indeed its
selected input blocks are children of differing previous
targets. By selecting one predecessor for each such node
and adding roots when needed, these targets belong to a
forest of bounded out-degree. Following any chosen predecessor moves
back one level, so each chain ends at an available root. The number
of roots used is at most the number of available roots.

We bound all such forests at once, with no restriction on
root selection. Within each level color the charts with a
bounded number of colors so that charts in one color are
disjoint. This is possible by the bounded overlap of
uniformly spaced cells of comparable length, including
around the seam. Add level parity to the coloring. Trials
at levels two apart are time-disjoint since
\[
 t_{j+2}-\tau_{j+2}
     =t_{j+1}+\tau_{j+1}-\tau_{j+2}>t_{j+1}.
\]
Consequently the crowding indicators in each of at most
\(\chi=O(1)\) colors are jointly independent under reference,
using chart arrows and separate seeds. Each has probability
at most \(p_n=CL^{-4}\). For a given forest with \(r\) roots
and \(k\) other distinct vertices the required crowding has
probability at most \(p_n^{k/\chi}\) by taking the largest
nonroot color. The root events are dropped from this estimate.

If there are \(N_*\le n^C\) potential vertices, at most
\(N_*^r C_1^{r+k}\) forests have these sizes. List the roots
and record a bounded child mask at each vertex in traversal
order, using a fixed ordering of each node's possible
children. The mask determines the children from their parent's label,
so it needs only a fixed number of bits per vertex. For a sufficiently large fixed \(C_2\), the
positive maximum of \(k-C_2rL\) over all forests with
crowded nonroots has a bounded reference exponential moment.
In detail, for large \(n\),
\(C_1 p_n^{1/\chi}\le e^{-4}\), so summing
\(N_*^r C_1^r e^{-4k}\) for \(k\ge C_2rL+z\) and
\(r\ge1\) gives \(Ce^{-2z}\). The empty forest has excess
zero. By \eqref{eq:entineq} the expected positive excess is
at most \(C(1+K)\) under the changed diagram law.

The expected number of available roots is at most
\(C(1+L)(1+K)\). For terminal irregularity, apply
\eqref{eq:irregular} to each spatial color at the deterministic
terminal time of each level. For confinement and comparator
failures, the tests within a spatial color of a level are
independent under reference, with negligible individual
probabilities. The count in this color has bounded exponential
moment, since for independent indicators
\(\E e^{\sum B_i}\le\exp((e-1)\sum\Prob(B_i=1))\).
Apply \eqref{eq:entineq} and sum the colors and levels,
including the constant number of first-level targets.
Therefore the expected total number of differing targets is
bounded by a polylogarithm times \(1+K\), by the forest bound.
Each differing target has at most two child input blocks,
so the same bound holds for the total number of selected
blocks, including the initial selection and the final copy.

\subsection{Joint entropy through the redraws}

Let \(\nu\) be fair product bits across all particle counts.
Before each redraw write \(A_j\) for the remaining arrows and
track \(D_j=D(\mathcal L(Z_j,A_j)\Vert\nu\otimes\calR_j)\), where
\(\calR_j\) is the Poisson law on that remaining time interval.
Initially \(D_0\le K\) by independent initialization and projection
to the remaining arrows.
Append the selected set \(S\) to both laws, with its actual
marginal independently in the reference. The chain rule
adds \(I(S;Z_j,A_j)\le H(S)\), where \(H\) denotes Shannon entropy.
Project to \((S,Z_{j,S^c},A_j)\). Under reference, the missing bits
have joint law \(\nu_S\) conditional on these data. Under the actual
law, further conditioning on the constraints \(\mathcal C_j\) yields
the refill law \(\nu_S(\cdot\mid\mathcal C_j)\) by fresh sampling,
with cost \(-\log\nu_S(\mathcal C_j)\). Convexity in the conditional
law bounds the entropy of the mixture by the average cost, even if
the constraints depend on arrows, past rows, or the discarded bits.
After refilling, drop \(S\), apply the arrows up to \(t_{j+1}\),
and forget the spent arrows. Under reference the row is product
before this advance and independent of all the arrows. Averaging
over the spent arrows leaves a product row independent of the
unused arrows, by stationarity. Data processing gives
Thus
\begin{equation}\label{eq:redrawentropy}
 D_{j+1}\le D_j+H(S)+\E[-\log\nu_S(\mathcal C_j)] .
\end{equation}
The same bound applies to the final copy with the point constraint
on the replacement bits.

Listing selected indices with a length field gives
\(H(S)\le C(1+\E|S|)L\).
A selected block can meet middle cuts of only a bounded number
of nearby good targets, each supplying at most \(L^{28}\)
cuts. At its fixed redraw time the number of extra splits in
all selected blocks is bounded by the number of irregular
potential descendants over all depths. Apply
\eqref{eq:irregular} to each disjoint depth at this time to
bound the expected number of these splits by \(C(1+L)(1+K)\).
The bridge estimate charges a polylogarithm per regular piece
and per pin. The exact copy at level \(J\) charges at most
\(m_J\log2\) per selected block. Using the disagreement count,
the total cost in \eqref{eq:redrawentropy} is at most a
polylogarithm times \(1+K\). The final comparison row is
\(Y_{T_*}\), supported on the half slice. Since
\(D(\mathcal L(Y_{T_*})\Vert\nu)=
D(\mathcal L(Y_{T_*})\Vert\pi)-\log\nu(\Omega_n)\),
we obtain \eqref{eq:redrawgoal}. For example, if a set of outputs
\(E\) is reachable from some input with reference probability \(r_E>0\),
condition the diagram on reachability and choose a witnessing input.
This costs \(\log(1/r_E)\) and the output law is supported on \(E\).
Equation~\eqref{eq:redrawgoal} then gives \(r_E\le e\,\pi(E)^{1/B_0}\).

\subsection{Fixed inputs and the physical mixing bound}

Let \(U=2n^{3/2}/b\) in physical time and fix an input
\(x\). Write \(q_x=Q_U(x,\cdot)\). Given \(r\ll q_x\),
tilt the rate-one arrow law by the density
\(dr/dq_x\) at the output from \(x\). Its cost is exactly
\(D(r\Vert q_x)\). Applying \eqref{eq:redrawgoal} with this
fixed \(x\) gives
\(D(r\Vert\pi)-B_0D(r\Vert q_x)\le B_0\).
For \(s>1\) define
\(D_s(q\Vert\pi)=(s-1)^{-1}\log\sum_y
 q(y)^s\pi(y)^{1-s}\).
Maximizing the last entropy difference over \(r\), by
normalizing the weights \(q_x^{B_0/(B_0-1)}\pi^{-1/(B_0-1)}\),
gives
\begin{equation}\label{eq:renyi}
 D_{B_0/(B_0-1)}(q_x\Vert\pi)\le B_0.
\end{equation}
This is a bound on each row's likelihood moment, as needed
below.

Use \eqref{eq:envelope} for the density of \(\mu P_U\),
and take \(h=B^{-1}\log g\) with \(B\ge\max(4L,B_0)\)
polylogarithmic. By H\"older with exponents \(B,B/(B-1)\)
and monotonicity of R\'enyi divergence in its order,
\[
 B\log Q_U(g^{1/B})(x)
 \le D_{B/(B-1)}(q_x\Vert\pi)+\log\E_\pi g
 \le B_0+\log2 .
\]
The monotonicity follows from convexity of the log moment
of the likelihood, which is zero at order one.
Multiplying \eqref{eq:endpoint} by \(B\) yields, with
another polylogarithmic \(A\ge1\),
\begin{equation}\label{eq:mixrec}
 \calH(\mu P_U)
 \le A[1+\calH(\mu)-\calH(\mu P_U)].
\end{equation}
The input is arbitrary. On rearranging, the entropy recursion
has multiplier \(A/(1+A)\) and fixed point \(A\).
Starting with entropy at most \(n\log2\),
\(O((A+1)L)\) slabs suffice to reach entropy at most \(2A\)
uniformly over starts.

Discard the part of the resulting density on
\(\{f>M_0\}\), where \(M_0=\exp((2A+1)L)\).
The lost mass is at most
\((2A+1/e)/\log M_0=O(1/L)\), since the negative part of
\(f\log f\) integrates to at most \(1/e\). The clipped
density has squared \(L^2\) norm at most \(M_0\), so its
centered part goes to zero in \(L^2\) after
\(O((A+1)L)\) adjoint contractions of length \(s_*\)
from Section~\ref{sec:comparison}, with a sufficiently large
constant. Restoring the missing mass changes the bound on
total variation by at most that mass. This proves the
upper mixing bound in Theorem~\ref{thm:main}.

\section{The stationary information upper bound}\label{sec:upper}

We first obtain a weighted count of possible right TASEP
outputs for a fixed diagram. In a physical duration \(T\)
write \(v=bT\) for reference time. For \(v\ge1\) start a
balanced binary tree on the ring with
\(N_0=\max(256,\lceil n/v^{2/3}\rceil)\) nearly equal cells.
Use nested rounded partitions as before. A node of scale
\(m\), the ceiling of the common length at its level, is a
leaf if \(m<L^{40}\). Otherwise give its chart the buffers
of Section~\ref{sec:contacts} and use the final reference
suffix of duration \(2\tau=2c_*m^{3/2}/L^8\) of the
diagram. This duration fits in \(v\) since
\(m\le\lceil v^{2/3}\rceil\).
Impose the full-suffix confinement test on the chart.
Separately, divide the suffix into \(r=\lceil L^2\rceil\)
time trials of equal length. For each trial take
\(a'=r L^8/\sqrt m\) in Section~\ref{sec:contacts}.
Use fresh seeds for all exterior arrows and initial data, and disjoint
chart arrows for the trials. On a regular
terminal chart with confinement, every attaining path to the
node is confined throughout the suffix and hence throughout
each trial. It follows from the two crossings that its middle
cut in each trial passes the corresponding candidate test
whenever the trial comparison paths are localized.

Call the node an arrow failure if full-suffix confinement
fails or every trial is crowded or has failed comparator
localization. This is a test of arrows and seeds alone.
Before imposing any terminal test, the failure probability
is negligible. The confinement failure is negligible, and
the independent trials have individual failure at most
\(CL^{-4}\) plus a negligible error, whose \(r\)-th power is
negligible. Let \(W\) count all arrow failures over potential
nonleaf nodes. Use spatial colors with disjoint charts
within each level. There are \(O(1+L)\) classes when levels
are kept separate. Within each class the failures are
independent, so the exponential moment of its count is at
most two, by the negligible probabilities and polynomial
number of nodes. H\"older across the classes gives
\begin{equation}\label{eq:W}
 \E_{\calR}\exp(W/(C(1+L)))\le2
\end{equation}
for a fixed \(C\). Here \(\calR\) includes the independent auxiliary seeds.

For a row \(y\), let \(\Lambda(y)\) count the potential
nonleaf nodes with irregular charts in \(y\). Given a
diagram and seeds, let \(\mathcal Y_\omega\) be the image of
the half slice under the diagram. Choose a representative
input for each output \(y\) in this image. There is a
prefix code for \(y\), conditional on the diagram, of length
at most \(A(N_0+W+\Lambda(y))\) in nats with a
polylogarithmic \(A\). To see this, visit the initial cells
in order. Split at an arrow failure or an irregular chart
and traverse both children. At a leaf send its bits. At a
successful node, use the first trial with localized comparison paths
and a short list of candidates. Send its number and the distinct
middle cuts of attaining paths to the node's target cuts in the
representative evolution. Send also their heights relative to the
first listed cut at that trial's midpoint. The list has at most
\(L^{28}\) entries. The coordinates and height differences
are of size \(O(n)\) by the chart and bounded slopes.
The decoder evaluates the minimum over raw suffix paths
confined to the chart with the encoded sources at the chosen
time and the encoded relative heights. At least one attaining
path is present for each target cut. Every admissible
competitor uses heights of the same representative, so this
restricted minimum determines each target height up to the
one additive constant. Taking differences recovers all bits
of the node. Flags distinguish splitting and encoding, and
fixed fields for list size, trial and entries, and deterministic
traversal make the code prefix-free. The number of visits is
at most \(N_0+2(W+\Lambda(y))\), since the counts include all
potential nodes and each split introduces two child visits.
Enlarging \(A\) accounts for all fields and leaf bits. Code
lengths are measured in nats by multiplying the number of bits by
\(\log 2\). Kraft's inequality now gives
\begin{equation}\label{eq:kraft}
 \sum_{y\in\mathcal Y_\omega} e^{-A\Lambda(y)}
       \le e^{A(N_0+W)}.
\end{equation}

For later use, a transposition changes \(\Lambda\) by
at most \(C(1+L)\), since only charts meeting one of the
two changed sites can change status, and only boundedly
many meet either site at each level. Also
\(\E_\pi\Lambda\) is negligible. On at most a fixed
fraction of the ring, the uniform slice has bounded density
relative to fair bits. Indeed for a word of length \(l\)
and count \(k\) its density ratio is
\[
 \frac{\Prob\{\mathrm{Bin}(n-l,1/2)=n/2-k\}}
      {\Prob\{\mathrm{Bin}(n,1/2)=n/2\}}
 \le C\sqrt{n/(n-l)}
\]
by binomial atoms and Stirling's bounds. Apply this to the
charts and sum the count tails over subintervals and nodes.

Take now a stationary physical trajectory with label
\(a=X_0\), and apply \eqref{eq:endpoint} to the conditional
law of \(X_u\) on a slab of duration \(T\). Form \(g_a\)
from the terminal conditional density \(f_a\) by
\eqref{eq:envelope}. The unconditional terminal row is
uniform, so \(\E_a f_a(y)=1\) for every \(y\).
Replacing the maximum defining \(g_a\) by a sum and using
the swap shell bound gives \(\E_a g_a(y)\le2\) at each
\(y\). Use the test
\[
 h_a(y)=B^{-1}(\log g_a(y)-A\Lambda(y))
\]
with \(B\ge C(1+L)(1+A)\), large enough for the one-swap
bound and \(A/B\le 1/(C(1+L))\) in \eqref{eq:W}.
For reference arrows independent of the physical labels
and starts, Jensen's inequality for the logarithm gives
\begin{align*}
 \E_{a,X_u}\log Q_T e^{h_a}(X_u)
 &\le \log\E_{\omega,a}\max_{y\in\mathcal Y_\omega} e^{h_a(y)}\\
 &\le \log\E_\omega
        \left(2\sum_{y\in\mathcal Y_\omega}
                    e^{-A\Lambda(y)}\right)^{1/B}\\
 &\le B^{-1}(\log2+A N_0)+\log2 .
\end{align*}
For the second line, at fixed \(\omega\), use
\[
 \E_a\max_{y\in\mathcal Y_\omega}e^{h_a(y)}
 \le \E_a\left(\sum_{y\in\mathcal Y_\omega}g_a(y)e^{-A\Lambda(y)}\right)^{1/B}
 \le \left(2\sum_{y\in\mathcal Y_\omega}e^{-A\Lambda(y)}\right)^{1/B}.
\]
The last step uses concavity and the uniform terminal marginal.
The third uses \eqref{eq:kraft} and \eqref{eq:W}.
The averaged left side of \eqref{eq:endpoint} times \(B\)
is at least \(I(u+T)-A\E_\pi\Lambda\), as \(g_a\ge f_a\).
The averaged entropy loss is \(I(u)-I(u+T)\). Thus, for a
polylogarithmic \(A'\ge1\) uniform over durations,
\begin{equation}\label{eq:inforec}
 I(u+T)\le A'\big(1+nT^{-2/3}+I(u)-I(u+T)\big).
\end{equation}
We used \(N_0\le C_b(1+nT^{-2/3})\). If \(bT<1\) the
trivial bound \(I(u+T)\le n\log2\) gives the same inequality
with a constant depending on \(b\), since \(I\) is
nonincreasing by data processing.

For \(1\le t\le n^{3/2}\), divide \([t/2,t]\) into
\(k=\lceil 10(A'+1)(1+L)\rceil\) equal slabs of length
\(T=t/(2k)\). After rearrangement \eqref{eq:inforec} has
multiplier \(A'/(1+A')\) and fixed point
\(A'(1+nT^{-2/3})\). The iterated initial term is
\(o(1)\) since \(I(t/2)\le n\log2\). As
\(nt^{-2/3}\ge1\), the fixed point is bounded by a
polylogarithm times \(nt^{-2/3}\). This proves the upper
information bound.

\section{Stationary block tests and the lower bounds}\label{sec:lower}

We give a separate comparison for reference block counts
at the scale of the line current fluctuations. It uses
\eqref{eq:tail} and a confined line competitor for the
ring variational formula.

\subsection{Confining a fair line competitor}

At density \(1/2\) on the line, for \(v\ge1\) and every
fixed \(A>0\) we have
\begin{equation}\label{eq:polyloc}
 \Prob\{\exists\text{ attaining wedge source }i
                  \text{ to }j\text{ with }|i-j|\ge d\}
   \le C_A(1+d/v^{2/3})^{-A},\qquad d\ge1.
\end{equation}
For \(d\le40v\) put \(\beta=d/(200v)\) and use the same
three-row tilt comparison as for \eqref{eq:source}, at
densities \(1/2,1/2\pm\beta\). We may take \(d/v^{2/3}\)
larger than a fixed constant. Give each current error budget
\(\beta d/10\), within the range of \eqref{eq:tail}, with
error \(C e^{-c d^3/v^2}\). Both exponents there have this
lower bound by \(\beta=d/(200v)\). For each of the three
inputs and each side of \(j\), require centered count
deviations over lengths \(w\ge d\) to be at most
\(\beta w/10\). On a shell \(2^k d\le w\le2^{k+1}d\),
the maximal Hoeffding bound for the centered Bernoulli
partial sums costs \(Ce^{-c 2^k\beta^2 d}\).
This follows by stopping the exponential supermartingale
of the centered sums at the threshold and optimizing its
parameter for the longest length in the shell.
The shell sum is \(O(e^{-c'd^3/v^2})\).
An attaining term at distance \(w\ge d\) would give
\(\beta w\le \beta^2v+\beta d/5+\beta w/5\), impossible
since \(\beta v=d/200\).
For \(d>40v\), the probability of depth at least
\(\lceil d/2\rceil\) is exponentially small in \(d\) by the
ordered path bound. A winning wedge must touch the actual
initial row at some attaining raw source. Indeed evaluate
an optimal path on the wedge through its base \(i\), and
compare to the same path on the actual row. The wedge
majorizes the row and the resulting outputs agree, so the
two initial heights on that path coincide. If the depth
is less than \(d/2\), a winner at distance at least \(d\)
requires a constant run of length at least \(d/2-O(1)\)
between the raw source and the wedge base. Such runs from
the \(O(d)\) possible raw sources cost \(Cd e^{-cd}\)
by fair product bits. This proves \eqref{eq:polyloc}.

Consider a stationary fair line evolution through
\(1\le v\le n^{3/2}\) and the target cut zero.
Set \(H_*=n/v^{2/3}\ge1\). With probability at least
\(1-C_A H_*^{-A}\), every attaining raw path to zero
stays within distance \(n/8\). To show this, bisect time
dyadically to depth \(k_*=\lfloor\log_2 v\rfloor\).
At level \(k\), the duration is \(v_k=v2^{-k}\).
Use a spatial grid of mesh
\(d_k=\lfloor c_3 n2^{-k/2}\rfloor\) bracketing
\([-n/8,n/8]\), with \(c_3>0\) a small fixed constant.
It suffices to consider \(H_*\) larger than a fixed
constant, so all meshes are positive and comparable to
\(c_3n2^{-k/2}\).
For each deterministic time interval at level \(k\),
require every grid endpoint to have all its attaining wedge
sources within \(d_k\).

The extreme wedge minimizers at the grid endpoints bound
the minimizers between grid endpoints. Indeed if \(i>i'\)
are minimizing sources for targets \(j<j'\) respectively,
the wedge difference monotonicity and the two optimality
inequalities force both terms to attain at both targets.
This gives monotonicity of the extreme minimizers.
For the fair line rows the extrema exist almost surely:
the raw dependence is finite, and a more distant wedge
can reach it only across a constant run. Thus the grid
test bounds the displacement of any attaining raw branch
with target between grid cuts by \(2d_k\). At deterministic
interval starts the input is stationary, so
\eqref{eq:polyloc} applies on every test.
There are \(O(2^{3k/2})\) tests at level \(k\), while
\(d_k/v_k^{2/3}\gtrsim H_*2^{k/6}\).
Taking the tail exponent in \eqref{eq:polyloc} large and
summing over \(k\) costs \(C_A H_*^{-A}\).

Impose in addition the depth bound of \(d_{k_*}\) in the
finest intervals for all integer targets in the grid region.
The error is at most \(Cnv\,4^{d_{k_*}}/d_{k_*}!\). For any fixed
\(B>0\), \(4^d/d!\le C_B(1+d)^{-B}\). Since
\(d_{k_*}\gtrsim H_*v^{1/6}\) and \(nv=H_*v^{5/3}\), taking
\(B>\max(A+1,10)\) bounds this error by \(C_AH_*^{-A}\).
The backward path to any finest time-grid point can
be decomposed into aligned dyadic intervals
with at most one piece per level. Use the displacement
bounds successively on those pieces. The induction stays
inside the spatial region since
\(2\sum_k d_k+d_{k_*}<n/8\) by choice of \(c_3\).
The finest-interval depth bound covers times between grid
times. This proves the claimed confinement.

\subsection{A one-sided comparison and time bisection}

Let \(J_v^{\rm ring}\) be the current at one cut in stationary
rate-one ring TASEP on the half slice. We show
\begin{equation}\label{eq:ringmoment}
 \E|J_v^{\rm ring}-v/4|\le C v^{1/3},
       \qquad 1\le v\le n^{3/2}.
\end{equation}
For an interval of deterministic length \(w\ge1\),
extend its starting row and arrows from a chart of radius
\(\lfloor n/5\rfloor\) at the cut to a line with fresh
exterior data. The extended law is bounded by a constant
times the fair stationary line law, by the slice density
bound and independence of future clocks at a deterministic
time. On confinement success, a line attaining path is a
ring competitor, so the ring increment is at most the
line increment when the heights are aligned at the cut
at the start of the interval. Under the fair line law
\(\E|J_w-w/4|^2\le Cw^{2/3}\) by integrating
\eqref{eq:tail} at half density, using the Poisson cut bound
above its deviation range. In fact an excess above \(w\)
requires more than \(5w/4\) cut-clock rings, whose second-moment
contribution is \(O(w^2e^{-cw})\). The same second moment about
\(w/4\) is bounded by a constant times this bound for the
extension. The failure probability is
\(C_A(n/w^{2/3})^{-A}\) by the preceding confinement estimate.

Prepare the extension on every deterministic node of the
time bisection tree down to durations in \([1,2)\).
Start at its root of length \(v\). At a successful node
stop, and at a failed nonleaf visit both children. At a
leaf one can use the actual ring increment, bounded above
by a Poisson cut count. The positive excess of total ring
current above \(v/4\) is bounded by the sum of positive
excesses on the stopped intervals. At a node of duration
\(w\) this contribution on its stop event is bounded by
a variable with second moment at most \(Cw^{2/3}\) from
the extension, or the cut clock at a leaf. A visit at
depth \(k\ge1\) requires failure at its deterministic
parent. By Cauchy--Schwarz the sum of expectations is at most
\[
 Cv^{1/3}\left(1+\sum_{k\ge1}2^{2k/3}
      C_A^{1/2}(H_*2^{2(k-1)/3})^{-A/2}\right).
\]
This is \(O(v^{1/3})\) for \(A>2\). Each estimate uses
the unconditional law at a deterministic node. The mean of the ring
current is \(vn/[4(n-1)]\), by the probability of the
pattern \(10\) at the cut. The expected negative excess
about \(v/4\) is therefore at most the positive one,
which proves \eqref{eq:ringmoment} by adding the two expected excesses.

\subsection{Information and total variation tests}

For an interval of \(m\le n/2\) sites, conservation expresses
its count change as the difference of its two boundary
currents. Thus under stationary \(Q\) its expected absolute
change at physical time \(t\) with \(bt\le n^{3/2}\) is at
most \(C_b(1+t)^{1/3}\), by \eqref{eq:ringmoment} or the
Poisson cut bound for \(bt<1\). The initial count has
maximal atom \(O(m^{-1/2})\), by the slice density bound
and the fair binomial atom estimate.

Choose odd \(m\) nearest \(D(1+t)^{2/3}\), with \(D\)
a sufficiently large fixed constant, and use
\(k=\lfloor n/(2m)\rfloor\) disjoint blocks of this length.
Take \(t\le c_p n^{3/2}\) with \(c_p\) small enough
to keep \(bt\le n^{3/2}\) and to ensure \(k\) exceeds
any prescribed fixed constant. The majority in a block
flips under \(Q\) with probability at most
\[
 C_b\left(\xi+m^{-1/2}+\frac{1}{\xi\sqrt D}\right)
\]
by splitting according to whether the initial count lies
within \(\xi\sqrt m\) of \(m/2\) and applying Markov's
inequality to the count change. By \eqref{eq:increments}
applied to the majority indicator, take \(\xi\) small
and then \(D\) large to make the physical flip probability
at most \(1/10\). Let \(S_0\) and \(S_t\) be the vectors
of block majority bits for the physical chain at the two
times. Under fair product the initial majority bits are
independent fair bits. Since their blocks occupy at most
half the ring, the slice has density bounded by a constant
on those bits and \(H(S_0)\ge k\log2-O(1)\).
From \(S_t\) and the flip indicators one can reconstruct
\(S_0\), so \(H(S_0\mid S_t)\le k h_2(1/10)\) by
subadditivity, where \(h_2\) is binary entropy.
Data processing yields \(I(t)\ge c k\) when \(k\)
is large enough. This gives \(I(t)\ge c'_p nt^{-2/3}\)
in the claimed range.

For \(m=n/2\) and any sequence \(t=o(n^{3/2})\),
the reference half-ring count changes by
\(o_{\Prob}(\sqrt n)\), by Markov's inequality and the mean
change bound above. Partition its one-time distribution
into any fixed number \(q\) of consecutive quantile bins of
masses \(1/q+O(n^{-1/2})\), using the maximal atom bound.
Outside a strip of width \(\xi\sqrt n\) at each bin
boundary, a mismatch requires a count change of that size.
The strip mass is at most \(Cq(\xi+n^{-1/2})\).
Taking \(n\to\infty\) and then \(\xi\downarrow0\) gives
vanishing bin mismatch under \(Q\). Each bin indicator
has vanishing mismatch under \(P\) by \eqref{eq:increments},
and summing over the fixed \(q\) preserves this conclusion.
The bin agreement probability for independent uniform rows
tends to \(1/q\). Thus the stationary pair under \(P_t\)
has total variation distance from the independent pair at
least \(1-1/q-o(1)\), and letting \(q\) grow gives distance
tending to one. This joint distance is
\(\E_\pi\|P_t(X_0,\cdot)-\pi\|_{\TV}\le d(t)\).
For a fixed tolerance below one, a subsequence with
\(t_{\rm mix}(\varepsilon)/n^{3/2}\to0\) would contradict
this lower bound. The worst-start lower bound follows.

\section*{AI disclosure}

This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}